\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,etoolbox,float}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{xurl}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\definecolor{ink}{HTML}{16595E}
\newtheorem{theorem}{Theorem}[section]\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbf Z}\newcommand{\F}{\mathbf F}\newcommand{\Q}{\mathbf Q}\newcommand{\PP}{\mathbf P}\newcommand{\A}{\mathbf A}\newcommand{\rad}{\operatorname{rad}}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{research}{Question}

\title[Fibre zeta functions from one count]{Fibre zeta functions from one projective cubic or one elliptic degree table}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Fibre zeta functions from one projective cubic or one elliptic degree table}}

\usepackage{tikz}\usetikzlibrary{arrows.meta,positioning,calc}\definecolor{ink}{HTML}{165466}\definecolor{rust}{HTML}{923F29}

\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{research}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\begin{document}
\begin{abstract}
For every separated scheme of finite type over the integers, one count of completed triple-degree arrays on a fixed elliptic threefold determines the entire zeta function of each special fibre. One point count on a single projective cubic hypersurface, geometrically integral in every fibre, also suffices. This construction works in every characteristic. We realize affine schemes by partial degree tables with entries zero and one and recover their points modulo arbitrary integers. The second construction gives sharp thresholds for grouped sampling of random subgroups and cosets. Over a finite local ring the exact number of shared-input cubic observations needed to recover zero counts is the dimension of the socle.
\end{abstract}
\maketitle
\tableofcontents

\part{Counting complete degree arrays}

\section{Degrees of elliptic quotients}
Let $E$ be a fixed complex elliptic curve without complex multiplication. For a tuple $f_i:E^3\to E$ put $d_{ijk}=\deg(f_i,f_j,f_k)$, with value zero when the triple projection is nondominant. Each group homomorphism to $E$ has an integral row $v_i\in\Z^3$. It is onto with connected kernel precisely when the row is primitive; we call such a map an elliptic quotient. Three components have degree $\det(v_i,v_j,v_k)^2$, since the integral row matrix acts on two copies of the rank-three period lattice. Each integral row homomorphism is defined over a field of definition of $E$. Allowing every morphism to $E$ gives the same complete arrays in our theorem: each morphism differs by translation from a homomorphism and the proof of the upper bound works on all integer rows.

For $m\ge2$ put
\[
 K(m)=m^2/\rad(m),\qquad D(m)=
 \begin{cases}2m&4\mid m,\\m&4\nmid m.\end{cases}
\]
The radical is the product of the distinct prime divisors. Use $K(m)$ to test the prescribed entries and $D(m)$ to record all degrees. In particular $D(m)\mid K(m)$, and both equal $m$ at squarefree moduli.
\begin{theorem}\label{main}
For every finite-type affine $X/\Z$ there is an effectively constructed partial $0,1$ table of triple degrees on $E^3$ whose full arrays of elliptic quotient maps satisfying the table are in natural bijection with $X(\Z)$. For every $m\ge2$, take all tuples of genuine elliptic quotient maps satisfying the partial table modulo $K(m)$, and reduce their full arrays modulo $D(m)$. These distinct arrays are in natural bijection with $X(\Z/m)$, compatibly with divisibility. Every morphism $X\to Y$ admits presentations for which its action in these bijections forgets target factors.
\end{theorem}

\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}p{.24\linewidth}p{.23\linewidth}X@{}}\toprule
Modulus & Test and record & Scalar recovery\\\midrule
Squarefree $m$ & Both modulo $m$ & At odd primes subtract adjacent squares. At $2$, $s^2$ gives $s$.\\
Odd $p^a$, $a\ge2$ & $p^{2a-1}$ and $p^a$ & Read $s^2-(s-1)^2=2s-1$ and divide by two.\\
$2^a$, $a\ge2$ & $2^{2a-1}$ and $2^{a+1}$ & The difference of squares modulo $2^{a+1}$ recovers $s$ modulo $2^a$.\\\bottomrule
\end{tabularx}\end{center}

\section{Projective incidence with squared determinants}
Write $[U,V,W]$ for the determinant of three labelled rows. Require all four triples on four frame rows to have squared determinant one. Over $\Z$, or over $R=\Z/K(m)$ in the congruence problem, the matrix of the first three rows is invertible with determinant of square one. Apply its inverse to every row. Each coordinate of the fourth row now has square one. Normalize its three coordinates by an inverse diagonal matrix and rescale each basis row back to its previous value. Every basis change has determinant of square one, and every individual row scaling uses a unit of square one. This gives the frame
\[
 I=(1,0,0),\quad J=(0,1,0),\quad O=(0,0,1),\quad H=(1,1,1)
\]
without changing any squared determinant over $R$. No sign choice needs to be shared between different prime factors. For every new affine row $P$ impose $[I,J,P]^2=1$. Divide it by its third coordinate to write $P=(x,y,1)$, again preserving the full array.

Prescribe collinearity by squared determinant zero. For every integer $u$,
\[
             u^2\equiv0\pmod{K(m)}\quad\Longleftrightarrow\quad u\equiv0\pmod m.\tag{1}
\]
Indeed $p^a\parallel m$ gives $p^{2a-1}\parallel K(m)$. Thus all normalized collinearities hold as ordinary determinant equations over $\Z/m$. For integral constraints they hold in $\Z$. All subsequent equations recovering coordinates have unit coefficients over either ring.

Intersect the axis $OI$ with $JH$ to give $A_1=(1,0,1)$ and $OJ$ with $IH$ to give $B_1=(0,1,1)$, in each case using the affine normalization. Take an extra slot $T$ with $[J,O,T]^2=1$ and normalize its first coordinate to one. Putting $T$ on $IJ$ and $A_1B_1$ forces $T=(1,-1,0)$. Each incidence on a named line means one determinant on distinct slot labels. Represent each scalar by the affine slot $A(s)=(s,0,1)$ on $OI$.\par
\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}p{.22\linewidth}X@{}}\toprule
Construction & Incidences\\\midrule
Copy to the second axis & $B(s)=(0,s,1)$ lies on $OJ$ and $A(s)T$.\\
Form $U(a,b)$ & $U(a,b)=(a,b,1)$ lies on $A(a)J$ and $B(b)I$.\\
Addition & $A(c),U(a,b),T$ have zero determinant precisely for $c=a+b$.\\
Multiplication & $O,U(1,b),U(a,c)$ have zero determinant precisely for $c=ab$.\\\bottomrule
\end{tabularx}\end{center}
The affine coordinates give these statements by direct substitution. They also show that every auxiliary is unique once the scalars are fixed. Impose scalar equality by collinearity with $J$. An arithmetic circuit for an integral affine presentation of $X$ uses these gates, constants $0,1$ and additive inverses imposed by addition. Independent copies of a scalar slot can be tied by equality. This avoids repeating any index within a triple and permits coincident geometric points at special inputs. Constant slots may be fresh affine axis points tied to $O$ or $A_1$.

\section{Recovering complete arrays at every modulus}
\begin{proof}[Proof of Theorem~\ref{main}]
Decode an integral or modular realizing tuple by the preceding normalization and evaluation. It gives an $X$-point. Every normalized row coordinate is a polynomial in that point over $\Z$ or $\Z/m$. In the congruence case the actual normalized tuple is taken over $\Z/K(m)$ and only its reduction modulo $m$ is determined by those polynomials. Changing the lift of a row modulo $m$ changes any determinant by a multiple of $m$, and its square by a multiple of $D(m)$: if $m$ is even then $(b+mh)^2-b^2=2mbh+m^2h^2\equiv0\pmod{2m}$. Thus the whole recorded array depends only on the decoded point.

The two triple degrees on $J,O,A(s)$ and $J,A_1,A(s)$ give $s^2$ and $(s-1)^2$. Their difference determines $s$ over $\Z$ and at all odd factors of $m$. If $2\parallel m$, read the binary residue from $s^2$. If $4\mid m$, subtract modulo $2m$ to determine $2s$ modulo $2m$ and hence $s$ modulo $m$. These tests prove that the full array recovers the point.

For the converse choose integral lifts of the scalar values at an $X(\Z/m)$-point. Place the frame and every auxiliary row in its displayed integral coordinates with literal designated coordinate $1$. The final gate equations may give nonzero multiples of $m$; their squares vanish modulo $K(m)$ by (1). Every unit requirement is a literal one. Each row is primitive, hence gives an elliptic quotient. Integral points supply genuine integral solutions by the same displayed coordinates. For $m\mid n$ both $D(m)\mid D(n)$ and $K(m)\mid K(n)$, and the polynomial coordinates give compatibility with reduction. To present a morphism append its source circuit to its target circuit, equating the old coordinates to their specified pullbacks. This presents the graph, and deleting its new slots gives the stipulated forgetful map.
\end{proof}
When $4\mid m$ the extra binary digit measures information lost by reducing ordinary squares modulo $m$. In the polynomial rows for an unconstrained scalar $s$, replacing $s$ by $s+m/2$ changes every determinant by a multiple of $m/2$, and consequently every squared determinant by a multiple of $m$ since $m\mid (m/2)^2$. These two inputs differ modulo $m$. The test (1) likewise uses the smallest prime-power exponent which forces a determinant to vanish modulo the given prime power.

\section{The integral scheme seen by all degree coordinates}
The rows in the normalized arithmetic configuration give a polynomial map over $\Z$ from $X$ to the affine space of complete degree arrays by squaring every triple determinant. Its scheme-theoretic image has coordinate ring the subalgebra generated by these complete degree functions on $X$. This is a question about the full observation map on the constructed incidence family. Merely writing a squared incidence equation over a nonreduced test ring can allow additional infinitesimal solutions; equation (1) handles that distinction for congruences.

\begin{theorem}\label{pinch}
Let $B$ be any finite-type $\Z$-algebra and $\bar B=B/2B$. The table for $X=\operatorname{Spec}B$ can be chosen so the entire algebra of polynomial observations generated by its holomorphic triple degrees is
\[
      B\times_{\bar B}\bar B^2
        =\{b\in B:\ \bar b\in\operatorname{im}(\mathrm{Frob}:\bar B\to\bar B)\}.
\]
Equivalently this is the image of the second ghost component $w_1:W_2(B)\to B$ of the length-two $2$-typical Witt ring. Both descriptions are natural in $B$, including rings with $2$-torsion. Its spectrum is the Ferrand pinching of $X$ along the map from its characteristic-two fibre to the spectrum of the image of Frobenius. The observation map onto this scheme is a finite universal homeomorphism and becomes an isomorphism over $\Z[1/2]$.
\end{theorem}
\begin{proof}
Choose algebra generators $x_1,\ldots,x_n$ for $B$. Add scalar slots computing each squarefree monomial $x_I=\prod_{i\in I}x_i$ by successive multiplication. Their witnesses are unique polynomials in the existing scalars, so the expanded normalized configuration still has coordinate ring $B$. Write $A\subset B$ for the subalgebra generated by all its squared triple determinants. It contains $x_i^2$ for each $i$, and contains
\[
          2x_I=x_I^2-(x_I-1)^2+1
\]
by the adjacent probes. Every monomial in the generators is a product of a monomial in the squares and a squarefree monomial, so $2B\subset A$ over arbitrary integral relations in $B$. All generators of $A$ are squares, and modulo two the squares form a subring. That subring is generated by the $\bar x_i^2$ over $\F_2$. Consequently the image of $A$ in $\bar B$ is precisely $\bar B^2$, giving the fibre product assertion and its affine pushout interpretation \cite{ferrand}.

In the usual zero-based indexing the second Witt ghost component is $w_1(b_0,b_1)=b_0^2+2b_1$ \cite[p.~8]{witt}. Such a value reduces to a square in $\bar B$. Conversely, if $\bar b$ is a square, lift any chosen square root to $b_0\in B$; then $b-b_0^2\in2B$, giving a Witt vector with $w_1=b$. This uses the image of the component, so uniqueness of a lift or ghost injectivity is unnecessary. Every ring homomorphism carries this image into the corresponding image by the same polynomial.

The generators $x_i$ satisfy their monic quadratic equations over $A$, so $B$ is finite over $A$ and the map is surjective on spectra. On points over an algebraically closed field it is injective: the $2x_i$ recover the scalars away from two, and squaring is injective on fields in characteristic two. Thus the finite surjection is radicial, hence a universal homeomorphism. The inclusion $2B\subset A$ gives the claimed isomorphism away from two.
\end{proof}

\begin{research}
Can the congruence construction recover the fibre functor on all finite local rings, with a number of degree slots independent of the ring and its nilpotence length?
\end{research}

\begin{corollary}\label{conductor}
For the affine line the algebra of full degrees is $\Z[s^2,2s]\cong\Z[a,b]/(b^2-4a)$. Its normalization is $\Z[s]$, its conductor in the normalization is $2\Z[s]$, and it is seminormal but not weakly normal.
\end{corollary}
\begin{proof}
Put $a=s^2$, $b=2s$. After reduction by the monic relation every polynomial has the form $F(a)+bG(a)$, and its image vanishes only when both polynomials vanish, by parity of exponents over $\Z$. The two rings have the same fraction field and $\Z[s]$ is integrally closed. If $f\Z[s]$ lies in the observation ring, then $\bar f$ and $s\bar f$ both belong to $\F_2[s^2]$, which forces $\bar f=0$. The reverse conductor inclusion was proved above. For seminormality use the square-cube criterion: if $f$ in the fraction field has $f^2,f^3$ in the observation ring then $f$ is integral, hence belongs to $\Z[s]$. The formal derivative of $\bar f^3$ vanishes, so $\bar f^2\bar f'=0$ and $\bar f\in\F_2[s^2]$. Thus $f$ belongs to the observation ring. Its normalization is a nontrivial finite birational universal homeomorphism, which proves failure of weak normality.
\end{proof}
\begin{corollary}\label{symmetry}
Let $P$ be the observation image of $\A^n_\Z$ in Theorem~\ref{pinch}. For the additive group scheme $G=\operatorname{Spec}\Z[h]/(2h,h^2)$, translation induces an isomorphism
\[
          G^n\times\A^n\ \longrightarrow\ \A^n\times_P\A^n,
          \qquad (h,x)\longmapsto(x,x+h).
\]
The degree algebra is the invariant ring for this action. The finite group scheme $G$ is trivial away from two and its characteristic-two fibre is $\alpha_2$, the kernel of Frobenius on the additive group.
\end{corollary}
\begin{proof}
The formulas $h\mapsto h\otimes1+1\otimes h$, $h\mapsto-h$ preserve the relations defining $G$. If two points over a commutative ring have identical observations, comparison of $x_i^2$ and $(x_i-1)^2$ gives $2h_i=0$ for their difference, and then $h_i^2=0$. Conversely, under these conditions every polynomial changes by an element $e$ of the ideal generated by the $h_i$. Each $e$ has $2e=e^2=0$, since the square of any sum in this ideal has vanishing cross terms and vanishing squares. Thus every squared determinant is preserved. These inverse formulas on points give the isomorphism. For invariance of a polynomial it is necessary, by setting all but one $h_i$ to zero successively, that every partial derivative of its mod-two reduction vanish. Over $\F_2$ this means that polynomial belongs to $\F_2[x_1^2,\ldots,x_n^2]$. Conversely the lifts of these generators and $2\Z[x_1,\ldots,x_n]$ are invariant. By Theorem~\ref{pinch} these are precisely the degrees' algebra. The presentation of $G$ gives its two stated fibres and shows why it is not flat over $\Z$.
\end{proof}
\section{The zeta function from one count}
\begin{corollary}\label{zeta}
For every separated scheme $S$ of finite type over $\Z$, one $0,1$ partial triple-degree table on this fixed $E^3$ has the following property. At each prime $p$ its number of distinct full degree arrays modulo $p$ of elliptic quotients satisfying the table modulo $p$ determines $Z(S_{\F_p},T)$, and hence all $\#S(\F_{p^j})$. The assertion holds at every prime of the chosen model.
\end{corollary}
\begin{proof}
Replace $S$ by the affine disjoint union $W$ of finitely many affine locally closed strata. This preserves all counts over finite fields. There is a uniform bound $B\ge1$ on numerator and denominator degrees of the fibre zeta functions in reduced form: the compactly supported trace formula and constructibility bound the sum of Betti numbers away from an auxiliary prime, and a second auxiliary prime treats that prime \cite{sga}. For $1\le j\le2B$ take the affine symmetric power of $W$ over $\Z[1/(2B)!]$, and add disjoint vertical components given by the symmetric powers of the true fibres at each excluded prime. The resulting affine $V_j/\Z$ has $\F_p$ count equal to the $j$th zeta coefficient. Indeed on the open base the quotient commutes with reduction because the group order is a unit, and Frobenius-stable multisets of geometric points in the fibre count the coefficient by the Euler product.

Choose $D$ strictly greater than the number of generators in a finite affine presentation of each $V_j$. Apply the theorem to the finite disjoint union of $\A^{D(j-1)}\times V_j$. Its $\F_p$ count is the integer with the zeta coefficients as its base-$p^D$ digits, without carries. Any two normalized rational functions of degrees bounded by $B$ that agree through degree $2B$ coincide by cross multiplication. This gives the recovery from one prime and one count with fixed decoder parameters $B,D$.
\end{proof}

\begin{corollary}\label{hyper}
There is a fixed smooth projective Kobayashi-hyperbolic threefold $Y/\Q$ with $Y(\Q)=\varnothing$ and a fixed non-CM elliptic curve $E/\Q$ such that these results hold for morphisms $Y\to E$ defined over $\Q$ with connected fibres, after multiplying all degrees by one fixed covering degree $r$. In particular one count at $p$ recovers the fibre zeta function also at primes dividing $r$.
\end{corollary}
\begin{proof}
We give the construction over $\Q$. Take the non-CM curve
$E:y^2+y=x^3-x^2-7820x-263580$ with $E(\Q)=\{O\}$ \cite{lmfdb}.
Choose a finite linear projection $f:E^3\to\mathbb P^3$ defined over $\Q$, with $A=f^*\mathcal O(1)$ very ample. Project a degree-$r$ hypersurface $D\subset\mathbb P^4$ from a fixed exterior point and form its pullback $Y$ to $E^3$. For $r$ large, smooth hyperbolic $D$ contain a nonempty Zariski open set by Brotbek \cite{brotbek}. The pulled-back hypersurface is smooth on a nonempty open by Bertini, since the linear system before monic normalization has no base points. The map $Y\to D$ is finite, so $Y$ is hyperbolic.

Write the equation of $D$ as a monic polynomial in the projection coordinate. Its coefficients evaluate surjectively, with a rational linear splitting, at $f(O,O,O)$. Prescribe a degree-$r$ field there by taking the characteristic polynomial of an element of $\Q(2^{1/r})$. The coefficient map from this field viewed as affine $r$-space is dominant, since over $\mathbb C$ it is the elementary symmetric map. Combining it with the kernel of evaluation gives a dominant parametrization. Rational parameters are Zariski dense, so choose one in the good open with nonzero discriminant. The fibre is then the spectrum of the field, whence $Y(\Q)$ is empty.

Finally $\pi:Y\to E^3$ is a smooth spectral variety over the threefold in the sense of Su and Wang \cite[Theorem 1.4]{sw}. Pullback is an isomorphism on geometric Picard groups, hence on the Picard varieties in characteristic zero. Duality identifies the Albanese varieties. Thus over the algebraic closure every map $Y\to E$ factors through $\pi$, up to translation, and uniqueness gives descent to $\Q$ for maps defined there.
Every integral row homomorphism, in particular every constructive witness above, is defined over $\Q$. The fibres $F$ of a primitive row on $E^3$ are translates of an abelian surface. For this spectral cover of a very ample bundle $A$ the restriction of the covering algebra to $F$ is $\bigoplus_{j=0}^{r-1} A^{-j}|_F$ as a module. Only its degree-zero summand has sections, so $\pi^{-1}(F)$ is connected. Projection formula multiplies triple degrees by $r$. Test the scaled labels modulo $rK(m)$ and record the full arrays modulo $rD(m)$. Multiplication by $r$ is a bijection from the residues modulo $D(m)$ onto the multiples of $r$ modulo $rD(m)$ even if $m$ and $r$ are not coprime.
\end{proof}
\begin{corollary}\label{pencils}
The same point sets and counts are realized by unrestricted morphisms $E^3\to\PP^1$ using the same slots, with constant labels $0,8$. For odd $m$ impose the labels modulo $K(m)$ and record the full arrays modulo $D(m)$. For even $m$ use $8K(m)$ and $8D(m)$, respectively. With integral constraints the integral complete arrays again give $X(\Z)$. For every separated finite-type $S/\Z$ the one-count fibre zeta assertion holds for unrestricted projective-line pencils. On the fixed hyperbolic $Y/\Q$ of Corollary~\ref{hyper} all these counts are attained by morphisms defined over $\Q$ after multiplying all degrees and the two moduli by $r$.
\end{corollary}
\begin{proof}
Every nonconstant map $E^3\to\PP^1$ factors through an elliptic quotient corresponding to a primitive row $v$ followed by a map of degree $\mu\ge2$. Indeed its Stein base is a curve, and the image of an abelian variety onto such a connected base curve is an elliptic quotient: equivalently the connected kernel of the globally generated line bundle pulled back from $\PP^1$ gives an abelian quotient on which the line bundle descends to an ample bundle of numerical dimension one. This quotient map has connected fibres. A connected elliptic quotient of $E^3$ is determined by a primitive integer row since its kernel is the connected kernel of a map to $E$ after isogeny. The degree of a triple of pencils is therefore $\mu_i\mu_j\mu_k [v_i,v_j,v_k]^2$. Each slot occurs in a prescribed positive triple, excluding constant maps for the stated congruences as well.

With integral prescriptions a triple of degree eight has all three multiplicities two and determinant of absolute value one. For even $m$, each prescribed positive triple has degree precisely of 2-adic valuation three: it is congruent to eight modulo $8K(m)$, with $K(m)$ even. Put $a_i=v_2(\mu_i)$. On the four frame slots every triple sum of its $a_i$ is odd and at most three. Comparing the four sums makes all four $a_i$ congruent modulo two, hence all are odd. Each is then one. On any other slot a prescribed positive triple uses two frame slots, forcing its $a_i$ likewise to be one. We may therefore use the integer weights $s_i=\mu_i/2$ and divide each observed degree and both moduli by eight. For odd $m$ instead set $s_i=\mu_i/2$ in $R=\Z/K(m)$, where two is a unit; eight is likewise invertible at both moduli. In either case every positive test now states
\[
                 s_i s_j s_k [v_i,v_j,v_k]^2=1\quad\text{in }R .
\]
All its weights and determinant are units. The ratios of any two frame weights are squares of units by comparing their two positive triples with the other two frame slots. Each remaining row also occurs in a positive triple with two frame slots; comparing that triple to a frame triple shows that every $s_i/s_O$ is a square of a unit in $R$. This argument supplies the roots by ratios of specified determinants, including over composite rings.

Choose units $u_i$ with $u_i^2=s_i/s_O$ and put $w_i=u_i v_i$. The numerical values divided by eight now have the form $s_O^3[w_i,w_j,w_k]^2$. The matrix of the first three weighted rows is invertible and satisfies $s_O^3[w_I,w_J,w_O]^2=1$. Multiplication by its inverse on all rows converts these numerical values exactly into squared determinants. Thus the normalization, decoding and two-precision argument in Theorem~\ref{main} apply to all such pencils. Every constructive witness for the reverse inclusion is a primitive row, followed by the fixed degree-two map $E\to E/\{\pm1\}\cong\PP^1$. This map and all row homomorphisms are defined over the original field of definition of the elliptic curve. Corollary~\ref{hyper}, its isomorphism on schemes of maps to $\PP^1$, and its covering-degree scaling prove the final assertion.
\end{proof}

\begin{research}
What is the least dimension of a fixed smooth projective source on which complete degree arrays can recover the local zeta functions of every finite-type scheme over the integers?
\end{research}

\part{Grouped observations and cubic fibres}

In the plane \(\mathbb F_2^2\), choose the hidden subspace by either of two rules. Under the first it is zero with probability \(1/3\) and the whole plane otherwise. Under the second it is uniformly one of the three lines. A single uniform draw from the chosen subspace has probability \(1/2\) of being zero and \(1/6\) at each other vector under either rule. Two draws from the same subspace distinguish the laws: only the first rule can produce a pair spanning the plane.
\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}p{.265\linewidth}X@{}}\toprule
Question & Conclusion\\\midrule
\hyperref[v281:mixing]{One mixing probability} & The threshold for \(\Pr(H=H_0)\) is the largest generator number on the support of \(\mu(H_0,-)\).\\
\hyperref[v281:statistics]{Any linear statistic} & The Möbius coefficients of its weighted values must vanish at every subgroup requiring more than \(k\) generators.\\
\hyperref[v281:socle]{A zero submodule} & Over a finite local ring the threshold is the dimension of the socle of the ambient module.\\
\hyperref[v281:cubic]{Cubic fibre counts} & The same number of shared observations is necessary and sufficient for the full histogram to determine the zero count.\\
\bottomrule\end{tabularx}\end{center}

\section{An observable part of a finite lattice}
Let \(G\) be a finite group, \(\mathcal L\) its lattice of subgroups, and \(\pi(H)\) the mass at \(H\). For a subgroup \(K\) write \(d(K)\) for its minimum number of generators. In particular \(d(1)=0\). The Möbius function \(\mu\) is characterized by \(\sum_{H\le J\le K}\mu(H,J)=\mathbf1_{H=K}\). Knowing the grouped law means knowing the probabilities of all ordered \(k\)-tuples. This is an identifiability question about the distribution, independent of finite-sample estimation.
\begin{theorem}\label{v281:mixing}
The least \(k\ge0\) for which the grouped law determines \(\pi(H_0)\) for every mixing law is
\[
       \max\{d(K):H_0\le K\le G,\ \mu(H_0,K)\ne0\}.
\]
To determine the entire mixing law the minimum is \(\max_{K\le G}d(K)\). Both statements hold for a finite module over a ring, with submodules and module generators.
\end{theorem}
\begin{proof}
At a tuple generating \(K\), the observed probability is \(F(K)=\sum_{H\ge K}\pi(H)|H|^{-k}\). Precisely the entries \(F(K)\) for \(d(K)\le k\) can be read from tuples. Möbius inversion gives
\[
      |H_0|^{-k}\pi(H_0)=\sum_{K\ge H_0}\mu(H_0,K)F(K).
\]
If an unobserved \(K\) has a nonzero coefficient, take
\(v(H)=|H|^k\mu(H,K)\) on the interval \(H\le K\) and zero elsewhere. Its upper sum with the weights \(|H|^{-k}\) is the point mass at \(K\), so its induced probability at every observable tuple is zero. Summing over tuples proves that \(v\) has total mass zero. Its positive and negative parts, normalized by their common mass, give two probability laws with identical observed data and different values at \(H_0\). Choosing \(H_0=K\) for a subgroup of largest generator number proves the full-law assertion. Only the generated subobject and finite-lattice inversion were used, so the argument applies unchanged to modules.
\end{proof}
\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.82cm]
\foreach \i in {-1,0,1}{\draw[black!50] (0,2)--(\i,1)--(0,0);}
\foreach \x/\label in {-1/L_1,0/L_2,1/L_3}{\node[draw=rust,fill=white,rounded corners,inner sep=3pt] at (\x,1){\(\label:-2\)};}
\node[draw=ink,fill=white,inner sep=3pt] at (0,2){\(V:+4\)};
\node[draw=ink,fill=white,inner sep=3pt] at (0,0){\(0:+2\)};
\node[text width=5.4cm,align=left,anchor=west,font=\small] at (1.75,1){For \(V=\mathbb F_2^2\) and one draw, the labels give the signed masses \(v(H)\). Dividing the two parts by six gives the laws in the opening example.};
\end{tikzpicture}
\end{center}
\begin{corollary}\label{v281:statistics}
Fix \(k\) and a real-valued function \(h\) on the subgroups. Put
\[
 c_h(K)=\sum_{H\le K}h(H)|H|^k\mu(H,K).
\]
The grouped observations determine \(\mathbb E_\pi h(H)\) for all laws \(\pi\) if and only if \(c_h(K)=0\) whenever \(d(K)>k\). When this holds, the expectation is \(\sum_{d(K)\le k}c_h(K)F(K)\).
The kernel on signed laws has one basis vector \(v_K\) for each \(K\) with \(d(K)>k\), where \(v_K(H)=|H|^k\mu(H,K)\) for \(H\le K\) and is zero elsewhere. The same assertions hold for finite modules.
\end{corollary}
\begin{proof}
The invertible weighted zeta transform \(\pi\mapsto F\) sends \(v_K\) to the coordinate vector at \(K\). Observing tuples retains exactly the coordinates indexed by \(d(K)\le k\). Thus the stated vectors are a basis for the kernel, and pairing with \(h\) gives \(c_h(K)\). Every basis vector has zero total mass by summation over observable tuples, so a sufficiently small perturbation of a strictly positive law in that direction remains a probability law.
\end{proof}

\begin{research}
What are the sharp sample requirements for stable recovery of the entire mixing law when the subgroup lattice grows with the ambient group?
\end{research}

For the one-draw law on \(V=\mathbb F_2^2\) in the introduction, there is only one missing coordinate, indexed by \(V\). The entire set of compatible laws is a line segment. Writing \(s=\pi(V)\), each nonzero vector occurs in a unique line, so its observed probability \(1/6\) determines that line's mass. Normalization then gives
\[
 \pi(L_i)=\tfrac13-\tfrac12s,\qquad
 \pi(0)=\tfrac12s,\qquad 0\le s\le\tfrac23 .
\]
For two draws the probability of spanning \(V\) is \(3s/8\), since six of the sixteen ordered pairs in \(V^2\) are bases.
\begin{center}
\begin{tikzpicture}[x=7.1cm,y=1cm]
\draw[ink,line width=1.2pt] (0,0)--(1,0);
\fill[ink] (0,0) circle (2.5pt);\fill[ink] (1,0) circle (2.5pt);
\node[above] at (0,0){\(s=0\)};\node[above] at (1,0){\(s=2/3\)};
\node[below,align=center,font=\small] at (0,0){three uniform lines\\spanning probability \(0\)};
\node[below,align=center,font=\small] at (1,0){zero or the plane\\spanning probability \(1/4\)};
\end{tikzpicture}
\end{center}

\section{The cost of an unknown translate}
\begin{theorem}\label{v281:cosets}
Let $G$ be a nontrivial finite group. Choose a random left coset of
a random subgroup with arbitrary joint law, then draw $k$ independent
uniform observations in that coset. The least sample size determining
the mass of $xH_0$ is
\[
 1+\max\{d(K):H_0\le K\le G,\ \mu(H_0,K)\ne0\}.
\]
For the entire mixing law the threshold is $1+\max_K d(K)$.
\end{theorem}
\begin{proof}
For each possible first observation $y$ the law evaluated at
$(y,yz_1,\ldots,yz_{k-1})$ is
\[
 \sum_{H\ge\langle z_1,\ldots,z_{k-1}\rangle}
            \pi(yH)|H|^{-k}.
\]
M\"obius inversion with $y=x$ gives sufficiency. For necessity choose
a missed $K$ with $\mu(H_0,K)\ne0$. Assign to every coset of $H\le K$
signed weight $|H|^k\mu(H,K)$ and zero elsewhere. Each observable
tuple has signed mass zero by inversion, since its differences cannot
generate $K$. Hence the total signed mass vanishes. Normalizing
the two parts gives equal laws on tuples and unequal masses at
$xH_0$. Zero observations never suffice on a nontrivial group.
\end{proof}

\section{Finite local rings}
Let \((R,\mathfrak m)\) be a finite commutative local ring, \(\kappa=R/\mathfrak m\), and \(|\kappa|=q\). The socle \(S(M)=\operatorname{Ann}_M(\mathfrak m)\) of a finite \(R\)-module \(M\) is a vector space over \(\kappa\).
\begin{corollary}\label{v281:socle}
The zero-submodule probability is identifiable exactly when \(k\ge\dim_\kappa S(M)\).
\end{corollary}
\begin{proof}
For \(K\subseteq S(M)\) of dimension \(j\), the vector-space lattice formula gives \(\mu(0,K)=(-1)^jq^{\binom j2}\). This follows by induction from the Gaussian binomial identity \(\sum_j\genfrac{[}{]}{0pt}{}{a}{j}_q(-1)^jq^{\binom j2}=0\) for \(a>0\). If \(0\ne K\) is not semisimple, then \(S(K)\) is nonzero and proper: take the last nonzero power of \(\mathfrak m\) acting on \(K\). By induction all proper submodules of \(K\) with nonzero Möbius value lie in \(S(K)\). Their values sum to zero there, so \(\mu(0,K)=0\). The largest generator number on the remaining support is \(\dim_\kappa S(M)\).
\end{proof}
For \(R=\mathbb F_q[x,y]/(x^2,y^2)\) the socle has basis \(xy\). One draw determines the probability of a zero ideal. The full ideal law needs at least two because \((x,y)\) needs two generators. For a finite \(p\)-group Hall's formula likewise identifies the threshold at the trivial subgroup with the maximum rank of an elementary abelian subgroup \cite{Hall}.

\section{Counting common zeros with shared input}
Start with \(X=V(f_1,\ldots,f_c)\) over \(R\). Evaluate the polynomials by a division-free arithmetic circuit. At each multiplication of two affine expressions \(L,M\) in inputs and earlier outputs introduce fresh variables \(a,b,d\) and rows \(a-L,\ b-M,\ d-ab\). Use affine output rows for the \(f_i\). Include split rows with one new variable when padding. Write \(g_1,\ldots,g_t\) for all rows, \(v\) for all base variables and \(H(v,w)=\sum_jw_jg_j(v)\). With all rows zero, each original point has a unique circuit evaluation, so the number of common row zeros is \(\#X(R)\). The polynomial \(H\) has degree at most three and is separately affine in the block of first operands, outputs and original inputs, the block of second operands, and the multipliers. We may always insert unused multiplication gates to obtain degree three.

Define the grouped histogram \(N_k(b)\), \(b\in R^k\), as the number of solutions of \(H(v,w_\ell)=b_\ell\) for \(1\le\ell\le k\), with the same \(v\) throughout. The \(w_\ell\) vary independently.
\begin{theorem}\label{v281:cubic}
Put \(S=S(R)\), \(s=\dim_\kappa S\). For each subspace \(W\le S\) choose a tuple \(b_W\in R^s\) spanning \(W\), padded with zeros. Then
\[
  |R|^{ts}\#X(R)=\sum_{W\le S}(-1)^{\dim W}q^{\binom{\dim W}2}N_s(b_W).
\]
For each \(k<s\) two polynomial systems over \(R\) of the same padded format have identical full grouped cubic histograms \(N_k\) and different zero counts.
\end{theorem}
\begin{proof}
At fixed \(v\), the values of the linear form fill the ideal \(I=(g_j(v))\), every value with \(|R|^t/|I|\) preimages. A spanning tuple \(b_W\) occurs precisely when \(W\le I\cap S\). The sum of the Möbius weights for those \(W\) vanishes unless \(I\cap S=0\). Every nonzero ideal has a nonzero socle, so only \(I=0\) contributes. Its contribution is \(|R|^{ts}\).

For sharpness apply the signed law in Theorem~\ref{v281:mixing} to the ideal \(K=S\). Its nonzero signed mass at the zero ideal is \(\mu(0,S)\). Realize the positive and negative integer multiplicities by assigning the corresponding ideals to residue vectors in \(\kappa^n\), filling unused vectors identically by the unit ideal. All residue classes have the same size. To implement the assignments by polynomials, choose \(L>0\) divisible by the order of the unit group and at least the nilpotence index of \(\mathfrak m\). The polynomial \(1-(x-a)^L\) is the indicator of the residue class of \(a\). Taking products of these indicators, then linear combinations of padded generating lists, gives two polynomial systems with the assigned image ideals. Their original linear-form histograms coincide by the signed-law construction and their zero counts differ.

It remains to check that lowering the degree to three preserves this equality. Take all the gate errors as coordinates \(e\), keeping the original input \(z\). They are triangular coordinates with inverse obtained by successive evaluation. Each output expression is \(f_i(z)+\sum_j h_{ij}(z,e)e_j\), since substituting \(e=0\) recovers the original. Absorbing the second term into the gate multipliers by translation gives the polynomial identity after a change of coordinates
\[
             H=\sum_i w_i f_i(z)+\sum_j e_j w'_j .
\]
For grouped observations the \(e\)'s are shared and each multiplier block undergoes its own translation. After padding both systems to equal gate and multiplier counts, the joint histograms are convolved with the same distribution of the split terms. They remain equal. This establishes sharpness when the observations consist of the entire grouped histogram.
\end{proof}

\section{A single geometrically integral projective cubic}
\begin{theorem}\label{histz}
For every separated finite-type scheme $S/\Z$ there is a projective
cubic hypersurface $Y/\Z$, geometrically integral in every fibre,
such that for each prime $p$ the single integer $\#Y(\F_p)$ determines
$Z(S_{\F_p},T)$. In particular it determines $\#S(\F_{p^j})$ for
all $j\ge1$.
\end{theorem}
\begin{proof}
Take the affine encoding scheme in the proof of Corollary~\ref{zeta}.
Using a division-free circuit, present it by equations of degree at
most two in $v$ variables $x_i$, including all gate outputs. Pad
with variables set to zero so $v\ge2$. Introduce $v$ new variables
$w_i$ with equations $x_i^2-w_i=0$. The count $N_p$ of affine
solutions is unchanged. Homogenize every equation to degree two
with a coordinate $z$, obtaining $g_1,\ldots,g_t$. At $z=0$ the
square equations force every $x_i=0$, and every $w_i$ is free.
Hence the number $M_p$ of affine common zeros of these homogeneous
forms, including the origin, is
\[
                 M_p=(p-1)N_p+p^v.
\]
Define $Y$ in $\PP^{2v+t}$ by the single cubic
$\sum_{i=1}^t y_i g_i(x,w,z)=0$. Two of the forms
$x_i^2-zw_i$ are coprime over every field. Primitivity and
linearity in $y$ therefore give geometric integrality, including
in characteristic two. Counting the linear fibres and removing
the origin gives
\[
 (p-1)\#Y(\F_p)+1
 =p^{2v+1}p^{t-1}+(p-1)p^{t-1}M_p .
\]
The two displayed identities recover $N_p$. The digit extraction
of Corollary~\ref{zeta} now recovers the full zeta function.
\end{proof}

\begin{research}
Can the cubic hypersurface in Theorem~\ref{histz} be chosen smooth
over $\Q$ while preserving a single-count formula at all primes of
good reduction?
\end{research}

\end{document}